\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ctrl}{\operatorname{ctrl}}
\newcommand{\rt}{\operatorname{rt}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathsf T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cO}{\mathcal O}
\newcommand{\bg}{\boldsymbol g}
\newcommand{\lexlt}{<_{\mathrm{lex}}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\ }

\title{Regular clusters and the \v{C}ern\'y bound\\[2pt]
{\large A proof by returns, free slots and adjugates}}
\author{John Thompson\thanks{The proofs in this paper are AI-written. The work was developed with
AI assistance (Claude, via Claude Code, and ChatGPT) and formalized in Lean~4; the author directed
the work. See the section \emph{Formalization} at the end.}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Let a synchronizing automaton have $n$ states and a subset $C$ of size $m$. Suppose some letters
act on $C$ as generators of a regular permutation group, and every word of length $s$ over those
letters sends all states into $C$. We prove the relative extension theorem and the reset bound
$(m-1)(n-1)+ms$, which implies the \v{C}ern\'y bound.
\end{abstract}

\section*{Introduction}

The \v{C}ern\'y conjecture asserts that every synchronizing deterministic automaton with $n$
states has a reset word of length at most $(n-1)^2$~\cite{Cerny}; see~\cite{Volkov} for a survey.
A recurring way to prove quadratic bounds is to enlarge subsets by taking preimages under short
words and then iterate this extension until all states have been captured. This point of view
underlies the circular, Eulerian, group-theoretic and one-cluster cases discussed below.

We consider automata containing a subset $C$ on which distinguished letters act as generators of a
regular permutation group, with the additional property that sufficiently long words in those
letters send every state into $C$. We call such a subset a regular cluster. If $|Q|=n$, $|C|=m$,
and $s$ is a length for which every distinguished word of length $s$ sends $Q$ into $C$, the main
result is the relative extension statement that every nonempty proper $S\subset C$ can be enlarged
inside $C$ by a word of length at most $n$ followed by a word of length $s$. Iterating this
extension gives
\[
  \rt\le (m-1)(n-1)+ms.
\]
Moreover one may always take $s\le n-m$, which yields
\[
  \rt\le (n-1)^2-(n-m)(n-m-1)\le (n-1)^2.
\]
Thus the \v{C}ern\'y bound follows for every synchronizing automaton with a regular cluster. The
use of full preimages to enlarge subsets is the extension method. Rystsov formulated it in terms of
increasing words for regular automata~\cite{Rystsov}; his notion of regularity includes the case in
which the transformations induced by words of length less than $n$ contain a regular permutation
subgroup. Pin proved the conjecture for circular automata of prime order~\cite{Pin}, Dubuc proved
it for all circular automata~\cite{Dubuc}, and Kari used an extension argument for Eulerian
automata~\cite{Kari}. Steinberg later isolated the averaging and ascending-chain mechanism common
to a number of these arguments~\cite{SteinbergAveraging}.

The regular-cluster hypothesis also gives an independent set with range $C$ in the sense of Carpi
and D'Alessandro~\cite{CarpiDAlessandro2009,CarpiDAlessandro2013}. Indeed, fix a tail $\tau$ and,
for each $g\in G$, choose a free word $u_g$ with $\phi(u_g)=g$. Then
\[
  W=\{\tau u_g : g\in G\}
\]
is independent with range $C$: for every $q\in Q$, the state $q\cdot\tau$ lies in $C$, and as $g$
ranges over $G$ the states $q\cdot\tau u_g$ run through $C$ exactly once. Thus automata with a
regular cluster form a particular class of locally strongly transitive automata.

Two special cases are especially close to the present result. If $C=Q$, the free letters give a
Cayley multigraph of a finite group. Rystsov's regular-subgroup criterion already yields a
quadratic bound in this setting~\cite{Rystsov}; Steinberg introduced % [T1]
\v{C}ern\'y Cayley graphs and studied them by group representation theory~\cite{SteinbergRep}. The
full-state relative-extension theorem and the Cayley-walk coefficient argument used below were
obtained in the author's unpublished manuscript~\cite{Thompson}. For a recent quadratic bound under
the weaker hypothesis of a transitive permutation group, together with an additional rank
hypothesis on the letters, see~\cite{ZhuTransitive}.

If $\Gamma=\{a\}$, then $G$ is cyclic and $a$ is a one-cluster letter with cycle $C$; taking $s$
to be the least admissible tail length gives the usual level. Quadratic bounds for one-cluster
automata were obtained by B\'eal, Berlinkov and Perrin~\cite{BBP}. % [T2]
Steinberg proved the \v{C}ern\'y bound when the cycle has prime length~\cite{SteinbergOneCluster}.
Kisielewicz, Kowalski and Szyku{\l}a then conjectured precisely the short relative-extension
property in this one-cluster setting~\cite[Conjecture~1]{KKS}. A recent preprint of Zhu proves
that conjecture at positive level and obtains the same parameter-dependent reset bound
$(m-1)(n-1)+ms$~\cite{ZhuOneCluster}. Theorems~\ref{thm:ext} and~\ref{thm:reset} extend this
one-cluster statement from a single cyclic free action to an arbitrary regular group action
on~$C$.

The proof separates the group action on $C$ from the behavior outside the cluster. A minimal
nonzero imbalance witness gives a short word and a filtration by the number of control letters.
Modulo the zero-sum rows supported on $C$, the successive dimensions of this filtration have total
size at most $n-m$; these dimensions determine how much free length is needed to return the
relevant rows to the cluster. After those returns are marked, the remaining free subwords become
variable slots whose effect is recorded on canonical quotients of a single invariant flag inside
the cluster-supported space. An adjugate degree estimate gives a linear relation among the
resulting slot substitutions. On the other hand, a Cayley-walk determinant expansion shows that the
coefficients in this relation are nonnegative, with strict positivity precisely in the available
length range. The nonextension hypothesis then makes every summand nonpositive while the original
witness contributes a strictly negative term, which is impossible. The reset bound follows by
combining the relative extension theorem with an initial compression into a nontrivial fibre.

\section{Regular clusters and the main results}

Let $(Q,\Sigma)$ be a finite deterministic automaton, with words acting on the right. Write
$n=|Q|$, and let $C\subseteq Q$ be nonempty, with $m=|C|$. Fix a nonempty set $\Gamma\subseteq
\Sigma$ of \emph{free letters}; the remaining letters are called \emph{controls}. For a word $w$,
let $\ctrl(w)$ denote its number of controls.

Assume that $C$ is identified with a finite group $G$ of order $m$, and that there are a map
$\phi:\Gamma\to G$ and an integer $s\ge 0$ such that:
\begin{enumerate}\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
  \item a free letter $a$ acts on $C$ as right multiplication by $\phi(a)$;
  \item the elements $\phi(a)$ generate $G$;
  \item every free word of length $s$ sends $Q$ into $C$.
\end{enumerate}
We call this a \emph{regular cluster}. A free word of length $s$ is a \emph{tail}. Because a tail
permutes $C$, its image on $Q$ is exactly $C$. Different free letters may have the same
restriction to $C$ and different actions outside $C$; identity restrictions are allowed. Extend
$\phi$ multiplicatively to free words, with $\phi(\varepsilon)=1$. Since $G$ is finite, every
element has a free representative: any inverse of a generator can be replaced by a nonnegative
power of that generator.

A \emph{reset word} sends all states to one state. The automaton is \emph{synchronizing} if such a
word exists, and its \emph{reset threshold} $\rt$ is the minimum length of a reset word.

\begin{theorem}[Relative extension]\label{thm:ext}
Suppose the automaton is synchronizing and has a regular cluster as above. For every nonempty
proper subset $S\subset C$, there are a word $v$ and a tail $\tau$ such that
\[
  |v|\le n,\qquad |\{c\in C : c\cdot v\tau\in S\}|>|S|.
\]
\end{theorem}

\begin{theorem}[Reset bound]\label{thm:reset}
Under the same hypotheses,
\[
  \rt\le (m-1)(n-1)+ms.
\]
Moreover, every free word of length $n-m$ sends $Q$ into $C$; this statement does not use the
synchronizing hypothesis. % [C7]
Consequently,
\[
  \rt\le (m-1)(n-1)+m(n-m)=(n-1)^2-(n-m)(n-m-1)\le (n-1)^2.
\]
\end{theorem}

The extension word is $v\tau$: the bound $n$ applies to $v$, and the final tail costs another $s$
letters. The tail may depend on $S$.

\section{Cayley-walk positivity}

The coefficient lemma in this section is the Cayley-walk positivity argument from~\cite{Thompson}.

Let $T_g$ be right translation by $g$ on rows indexed by $C\cong G$, and put
\[
  A=\sum_{a\in\Gamma}T_{\phi(a)},\qquad d=|\Gamma|.
\]
Thus $A$ is the adjacency matrix of the Cayley \emph{multigraph} with one edge
$x\xrightarrow{a}x\phi(a)$ for each free letter $a$. Parallel edges retain their letter labels.
Every edge has weight $1$.

Let $\ell(g)$ be the length of a shortest free word representing $g$, and define
\[
  R_g(t)=\sum_{h\ge 0}\#\{u\in\Gamma^h : \phi(u)=g\}\,t^h.
\]
All series are formal: $t$ records a length, and $[t^N]$ means to take the coefficient of $t^N$.
No convergence is used. To compute a coefficient of degree $N$, only words of length at most $N$
are needed.

Let $V$ be the zero-sum rows supported on $C$, so $\dim V=m-1$. The constant rows on $C$ form a
complementary $A$-invariant line, on which $A$ acts as $d$. Hence
\begin{equation}\label{eq:2.1}
  p(t):=\det(I-tA|_V)=\frac{\det(I-tA)}{1-dt}.
\end{equation}

\begin{lemma}[Cayley-walk positivity]\label{lem:2.1}
Recall that $\Gamma\neq\varnothing$ and that the elements $\phi(a)$, $a\in\Gamma$, generate
$G$. % [C3]
For $q\ge 0$, $N\ge 0$ and $g_0,\dots,g_q\in G$, put
\begin{equation}\label{eq:2.2}
  K_{q,N}(g_0,\dots,g_q)=[t^N]p(t)\prod_{i=0}^{q}R_{g_i}(t).
\end{equation}
If $N\ge m-1-q$, these coefficients are nonnegative, and
\begin{equation}\label{eq:2.3}
  K_{q,N}(g_0,\dots,g_q)>0\quad\iff\quad\sum_{i=0}^{q}\ell(g_i)\le N.
\end{equation}
\end{lemma}

The determinant in \eqref{eq:2.2} may have coefficients of both signs. The lemma says that, after
words are collected by their group elements, the specified coefficients are nonnegative. Their
support is exactly the range described in \eqref{eq:2.3}.

\begin{proof}
Left translation preserves edge labels, so $R_g(t)$ counts unrestricted walks from any vertex $x$
to $xg$. In particular, the choice of starting vertex does not change this scalar series.

For $U\subseteq G$, let $A_U$ be the principal submatrix on $U$, and put
\[
  D_U(t)=\det(I-tA_U),\qquad D_\varnothing(t)=1.
\]
For a possibly empty list $g_1,\dots,g_k$ and an integer $N$, define
\[
  H_U(g_1,\dots,g_k;N)=[t^N]\frac{D_U(t)}{1-dt}\prod_{i=1}^{k}R_{g_i}(t).
\]
A coefficient of negative degree is zero, and an empty product is $1$. We shall prove that,
whenever $N\ge |U|-k$,
\[
  H_U(g_1,\dots,g_k;N)\ge 0,
\]
and, for $k\ge 1$ and the same $N$, % [C2]
\[
  H_U(g_1,\dots,g_k;N)>0\quad\iff\quad\sum_{i=1}^{k}\ell(g_i)\le N.
\]
We use induction on $|U|$. Coefficients with $N<0$ are already zero, and the proposed
strict-positivity condition is then false.

\step{1. Boundary cases.} If $P(t)=\sum_{j=0}^{a}p_jt^j$ and $N\ge a$, then expanding the
geometric series gives
\[
  [t^N]\frac{P(t)}{1-dt}=\sum_{j=0}^{a}p_jd^{N-j}=d^NP(1/d).
\]
Since $\deg D_U\le |U|$, the empty-list formula follows:
\[
  H_U(;N)=d^ND_U(1/d)=d^{N-|U|}\det(dI-A_U).
\]
For $U=G$, every row of $A$ sums to $d$, so $d$ is an eigenvalue and the determinant vanishes.

For nonempty proper $U$, strong connectivity supplies a walk from each vertex of $U$ to its
complement. Choose $L$ at least as large as all these exit lengths. Each exit walk extends to a
labelled walk of length $L$, because $\Gamma$ is nonempty. There are $d^L$ unrestricted labelled
walks of length $L$ from each vertex, whereas $A_U^L$ counts only those that stay in $U$. Thus
every row sum of $A_U^L$ is strictly less than $d^L$, and
\[
  \rho(A_U)^L=\rho(A_U^L)\le\|A_U^L\|_\infty<d^L.
\]
Here $\rho(B)$ is the maximum modulus of an eigenvalue, and
$\|B\|_\infty=\max_i\sum_j|B_{ij}|$ is the maximum absolute row sum. For any square matrix $B$,
$\rho(B)\le\|B\|_\infty$: if $Bv=\lambda v$ and $|v_i|=\max_j|v_j|>0$, then
\[
  |\lambda||v_i|=\Bigl|\sum_jB_{ij}v_j\Bigr|\le\sum_j|B_{ij}||v_j|\le\|B\|_\infty|v_i|.
\]
Apply this to each eigenvalue. In the displayed application, the strict inequality comes from the
missing exit walks, not from the norm inequality alone. Consequently $\rho(A_U)<d$. Every real
eigenvalue contributes a positive factor $d-\lambda$ to $\det(dI-A_U)$, and each nonreal conjugate
pair contributes $|d-\lambda|^2>0$. The determinant is therefore positive. For $U=\varnothing$,
its value is $1$ by convention.

The other boundary case is $U=\varnothing$ with $k\ge 1$. Then
\[
  H_\varnothing(g_1,\dots,g_k;N)=[t^N]\frac{1}{1-dt}\prod_iR_{g_i}(t).
\]
Each factor $R_{g_i}$ has nonnegative coefficients, starts in degree $\ell(g_i)$, and has a
positive coefficient in that degree. The geometric series has a positive coefficient in every
nonnegative degree. Hence the displayed coefficient is positive precisely when the sum of the
lengths is at most $N$.

\step{2. A cofactor counts simple paths.} For $p,y\in U$, let $\cP_U(p,y)$ be the set of labelled
directed paths from $p$ to $y$ with no repeated vertices. When $p=y$, this set contains only the
length-zero path. For $y\notin U$ we put $\cP_U(p,y)=\varnothing$. % [C4]
Write $V(\pi)$ for the set of vertices on a path $\pi$, and $|\pi|$ for its number of edges. We
claim that
\begin{equation}\label{eq:2.4}
  D_U(t)(I-tA_U)^{-1}_{py}=\sum_{\pi\in\cP_U(p,y)}t^{|\pi|}D_{U\setminus V(\pi)}(t).
\end{equation}
The inverse exists as a formal matrix series because its constant matrix is $I$. Explicitly,
\[
  (I-tA_U)^{-1}=\sum_{h\ge 0}t^hA_U^h.
\]
The $(p,y)$ entry of $A_U^h$ counts labelled walks of length $h$ from $p$ to $y$ staying in $U$:
multiplication chooses each next edge, and summation over intermediate vertices joins the edges.
Thus the inverse records precisely these walks by length.

To see the identity, put $M=I-tA_U$ and $M(z)=M-zE_{yp}$, where $E_{yp}$ has a single $1$ in row
$y$, column $p$. Write $C_{yj}$ for the corresponding cofactors of $M$. These cofactors do not
change when $z$ is introduced: their defining minors omit row $y$. Expansion along that row
therefore gives
\begin{align*}
  \det M(z)&=\sum_{j\neq p}M_{yj}C_{yj}+(M_{yp}-z)C_{yp}\\
  &=\det M-zC_{yp}.
\end{align*}
Thus the coefficient of $-z$ is
\[
  C_{yp}=\adj(M)_{py}=\det(M)(M^{-1})_{py}.
\]

Now compute the same coefficient from the permutation expansion
\[
  \det M(z)=\sum_{\sigma\in\mathfrak S_U}\sgn(\sigma)\prod_{u\in U}M(z)_{u,\sigma(u)}.
\]
The variable $z$ occurs only in row $y$, column $p$. Thus choosing its summand $-z$ forces
$\sigma(y)=p$, and after extracting $-z$ the contribution of $\sigma$ is
\[
  \sgn(\sigma)\prod_{u\neq y}M_{u,\sigma(u)}.
\]
First suppose $p\neq y$. The cycle of $\sigma$ containing $y\mapsto p$ has the form
\[
  y\longmapsto p=x_0\longmapsto x_1\longmapsto\cdots\longmapsto x_h=y.
\]
Deleting the distinguished arrow $y\to p$ leaves a path $\pi$ from $p$ to $y$ with no repeated
vertices. A nonzero contribution requires every ordinary arrow to be an edge of the Cayley
multigraph. Expand the multiplicities on this path into their separate letter choices, while
leaving all other matrix entries unexpanded. We thereby obtain one contribution for each labelled
path $\pi$ and each permutation $\tau$ of $W=U\setminus V(\pi)$.

This correspondence works in both directions: $\sigma$ determines its distinguished cycle and its
restriction $\tau$ to $W$; conversely, adjoining $y\to p$ to a simple path and combining the
resulting cycle with $\tau$ determines $\sigma$ uniquely. The cycle and $\tau$ have disjoint
supports, so their signs multiply. Since the cycle has length $h+1$, its sign is $(-1)^h$, and its
$h$ ordinary entries contribute $(-t)^h$ for each choice of the path's labels. Hence, after
extracting $-z$, the total contribution associated to $(\pi,\tau)$ is
\[
  t^h\sgn(\tau)\prod_{u\in W}M_{u,\tau(u)}.
\]
For a fixed labelled path, summing over all $\tau$ gives
\[
  t^h\sum_{\tau\in\mathfrak S_W}\sgn(\tau)\prod_{u\in W}M_{u,\tau(u)}=t^h\det M_W=t^hD_W(t).
\]
Here $M_W=I-tA_W$ is the principal submatrix on the unused vertices. Its entries, including
diagonal factors $1-t(A_W)_{uu}$, are exactly those left after the distinguished cycle is removed.
Parallel edges have been counted separately by their letters, so no extra path weights are needed.

If $p=y$, choosing $-z$ instead forces $p$ to be a fixed point. It contributes the length-zero
path $(p)$, and summing the residual permutations gives $D_{U\setminus\{p\}}(t)$. A loop at $p$
contributes no additional term: in that diagonal entry we have already selected the summand $-z$.
This proves \eqref{eq:2.4} in both cases.

\step{3. First exit and the coefficient range.} Suppose now that $U\neq\varnothing$ and $k\ge 1$.
Choose $p\in U$ and put $y=pg_1$. A walk from $p$ to $y$ either stays in $U$, or has a first exit
edge $z\xrightarrow{a}v$ with $z\in U$ and $v\notin U$. The walks before that exit are counted by
$(I-tA_U)^{-1}_{pz}$; the exit contributes $t$; and the unrestricted walks from $v$ to $y$ are
counted by $R_{v^{-1}y}(t)$. Writing $B_U(t)=(I-tA_U)^{-1}$, the decomposition itself is
\[
  R_{g_1}(t)=
  \begin{cases}
    (B_U(t))_{py}, & y\in U,\\
    0, & y\notin U
  \end{cases}
  \;+\sum_{\substack{z\in U,\ a\in\Gamma\\ v=z\phi(a)\notin U}}(B_U(t))_{pz}\,t\,R_{v^{-1}y}(t).
\]
A walk that leaves is counted once, at its first exit; its suffix may subsequently re-enter $U$.
Multiplying this identity by $D_U$ and applying \eqref{eq:2.4} gives
\begin{equation}\label{eq:2.5}
\begin{split}
  D_U(t)R_{g_1}(t)={}&\sum_{\pi\in\cP_U(p,y)}t^{|\pi|}D_{U\setminus V(\pi)}(t)\\
  &+\sum_{\substack{z\in U,\ a\in\Gamma\\ v=z\phi(a)\notin U}}\ \sum_{\pi\in\cP_U(p,z)}
  t^{|\pi|+1}D_{U\setminus V(\pi)}(t)R_{v^{-1}y}(t).
\end{split}
\end{equation}
The first sum is empty if $y\notin U$. The residual series in the second sum remains
unrestricted, even though a smaller determinant now appears. At the next inductive step, left
translation lets us represent this same series starting at any vertex of the smaller set. No
translation-invariance of the deleted vertices is required.

Multiply \eqref{eq:2.5} by $\prod_{i=2}^{k}R_{g_i}(t)/(1-dt)$ and take the coefficient of $t^N$.
There are two kinds of summands.

A completed path of length $h$ deletes $h+1$ vertices and removes the first walk factor. With
$U'=U\setminus V(\pi)$, it contributes
\[
  H_{U'}(g_2,\dots,g_k;N-h),\qquad N-h\ge |U'|-(k-1).
\]
An internal path followed by an exit, of total length $h$, deletes the $h$ vertices of its
internal path and replaces the first factor by $R_{v^{-1}y}$. Its contribution is
\[
  H_{U'}(v^{-1}y,g_2,\dots,g_k;N-h),\qquad N-h\ge |U'|-k.
\]
Both inequalities follow directly from $N\ge|U|-k$: the quantity $N-|U|+k$ is unchanged in either
branch. Every $U'$ is smaller than $U$, so induction makes every summand nonnegative.

\step{4. When the coefficient is positive.} If $\sum_i\ell(g_i)>N$, the product of the walk series
starts above degree $N$, so the coefficient is zero. For the converse, suppose
$\sum_i\ell(g_i)\le N$ and follow a shortest labelled path from $p$ to $y=pg_1$. Such a path has no
repeated vertices.

If it stays in $U$, use its completed-path summand. Its length is $h=\ell(g_1)$, and the remaining
length sum is at most $N-h$. If another walk factor remains, induction makes this summand positive.
If the list becomes empty, at least one vertex has been deleted, so $U'\subsetneq G$; the
empty-list formula makes the summand positive.

If the path first exits after $h$ steps at $v$, use the corresponding exit summand. A suffix of a
shortest path is shortest, so
\[
  \ell(v^{-1}y)=\ell(g_1)-h.
\]
The new length sum is therefore at most $N-h$, and induction again gives a positive summand. In
either case at least one summand is positive and all others are nonnegative. This proves the
asserted statement for $H_U$.

\step{5. Apply the result to $K_{q,N}$.} Take $U=G$ and a list of $k=q+1$ elements, now indexed as
$g_0,\dots,g_q$. The required index condition becomes exactly
\[
  N\ge|U|-k=m-(q+1)=m-1-q.
\]
Using \eqref{eq:2.1}, we obtain
\begin{align*}
  K_{q,N}(g_0,\dots,g_q)&=[t^N]p(t)\prod_{i=0}^{q}R_{g_i}(t)\\
  &=[t^N]\frac{D_G(t)}{1-dt}\prod_{i=0}^{q}R_{g_i}(t)\\
  &=H_G(g_0,\dots,g_q;N)\ge 0.
\end{align*}
Since $q+1\ge 1$, the strict-positivity assertion also applies: this coefficient is positive
exactly when $\sum_{i=0}^{q}\ell(g_i)\le N$. The exceptional zero for an empty list on $G$ is
therefore not the case under consideration. If the induction reaches an empty list, it has
already deleted at least one vertex, and its terminal determinant is strictly positive. This
proves both assertions about $K_{q,N}$.
\end{proof}

\section{Choose one minimal witness}

Fix $\varnothing\neq S\subsetneq C$ and suppose, for a contradiction, that
\begin{equation}\label{eq:3.1}
  \nu_\tau(v):=|\{c\in C : c\cdot v\tau\in S\}|\le|S|\quad\text{for every $|v|\le n$ and every
  tail $\tau$.}
\end{equation}
The witness will be chosen over all tails. This matters because one part of the proof changes the
tail while keeping its length fixed.

\subsection{Imbalance rows and minimality}

Write $P_w$ for the transition matrix of $w$, acting on rows, with $P_{vw}=P_vP_w$. Let
$c=\one_C$ be the indicator row of $C$, and put
\[
  u_v=cP_v-c,\qquad x_\tau=P_\tau\one_S^\T.
\]
Every free letter permutes $C$, so its imbalance is zero. A tail also permutes $C$, and hence
\[
  cx_\tau=cP_\tau\one_S^\T=c\one_S^\T=|S|.
\]
Since $c=\one_C$, we have
\[
  cP_vP_\tau\one_S^\T=\sum_{q\in C}\one_S(q\cdot v\tau)=|\{q\in C : q\cdot v\tau\in S\}|
  =\nu_\tau(v).
\]
Therefore
\begin{equation}\label{eq:3.2}
  u_vx_\tau=(cP_v-c)P_\tau\one_S^\T=\nu_\tau(v)-|S|.
\end{equation}
Also, using $P_{vw}=P_vP_w$ and inserting and subtracting $cP_w$,
\begin{equation}\label{eq:3.3}
\begin{split}
  u_{vw}&=cP_vP_w-c\\
  &=(cP_v-c)P_w+(cP_w-c)\\
  &=u_vP_w+u_w.
\end{split}
\end{equation}
Finally, applying \eqref{eq:3.3} with $v=f$ gives $u_{fw}=u_fP_w+u_w$, and so
\begin{equation}\label{eq:3.4}
\begin{split}
  u_fP_wx_\tau&=u_{fw}x_\tau-u_wx_\tau\\
  &=(\nu_\tau(fw)-|S|)-(\nu_\tau(w)-|S|)\\
  &=\nu_\tau(fw)-\nu_\tau(w).
\end{split}
\end{equation}
If $v=a_1\cdots a_k$, iterating \eqref{eq:3.3} yields
\begin{equation}\label{eq:3.5}
  u_v=\sum_{i=1}^{k}u_{a_i}P_{a_{i+1}\cdots a_k}.
\end{equation}

We first show that a triple $(f,w,\tau)$ with $f$ a letter, $\tau$ a tail, and
\[
  u_fP_wx_\tau\neq 0
\]
exists. Let $v=a_1\cdots a_k$ be a reset word and fix any tail $\tau$. Since $v$ is a reset word,
all states of $C$ have the same image under $v\tau$. Consequently either every state of $C$ is
sent into $S$ or no state of $C$ is sent into $S$, and hence
\[
  \nu_\tau(v)\in\{0,m\}.
\]
Because $\varnothing\neq S\subsetneq C$, we have $0<|S|<m$, so $\nu_\tau(v)\neq|S|$.
Equation~\eqref{eq:3.2} therefore gives $u_vx_\tau\neq 0$. Multiplying \eqref{eq:3.5} on the right
by $x_\tau$ gives
\[
  u_vx_\tau=\sum_{i=1}^{k}u_{a_i}P_{a_{i+1}\cdots a_k}x_\tau.
\]
Since the left-hand side is nonzero, at least one summand is nonzero. Taking $f=a_i$ and
$w=a_{i+1}\cdots a_k$ for such an index $i$ gives the required triple.

Among all triples with $u_fP_wx_\tau\neq 0$, choose one for which
\[
  (\ctrl(w),|w|)
\]
is lexicographically minimal. Put
\[
  r=\ctrl(w).
\]
The letter $f$ must be a control: if $f$ were free, then $cP_f=c$, so $u_f=cP_f-c=0$, contrary to
$u_fP_wx_\tau\neq 0$.

By minimality,
\[
  u_aP_zx_\sigma=0\quad\text{whenever}\quad(\ctrl(z),|z|)\lexlt(r,|w|),
\]
for every letter $a$ and every tail $\sigma$. In particular,
\begin{equation}\label{eq:3.6}
  u_aP_zx_\sigma=0\quad\text{if }\ctrl(z)<r,\quad\text{for every letter $a$ and every tail
  $\sigma$.}
\end{equation}

We next show that every word containing at most $r$ controls has neutral imbalance. Namely,
\begin{equation}\label{eq:3.7}
  \nu_\sigma(v)=|S|\quad\text{if }\ctrl(v)\le r,\quad\text{for every tail $\sigma$.}
\end{equation}
Write $v=a_1\cdots a_k$. By \eqref{eq:3.5},
\[
  u_vx_\sigma=\sum_{i=1}^{k}u_{a_i}P_{a_{i+1}\cdots a_k}x_\sigma.
\]
If $a_i$ is free, then $u_{a_i}=0$. If $a_i$ is a control, the suffix $a_{i+1}\cdots a_k$ contains
at most $r-1$ controls, because the whole word $v$ contains at most $r$ controls and $a_i$ itself
is one of them. Thus \eqref{eq:3.6} makes this summand zero. Every summand is therefore zero, and
hence $u_vx_\sigma=0$. By \eqref{eq:3.2},
\[
  \nu_\sigma(v)-|S|=u_vx_\sigma=0,
\]
which proves \eqref{eq:3.7}. In the case $r=0$, every letter of $v$ is free, so the same
conclusion follows directly from $u_{a_i}=0$. Neither \eqref{eq:3.6} nor \eqref{eq:3.7} requires a
bound on the length of the word involved.

From now on, fix the chosen initial imbalance and write
\[
  u=u_f.
\]

\subsection{Why the witness is short}

Let $w=a_1\cdots a_k$, and consider its $k+1$ prefix rows
\begin{equation}\label{eq:3.8}
  u,\quad uP_{a_1},\quad\dots,\quad uP_{a_1\cdots a_k}=uP_w.
\end{equation}
These rows are linearly independent. Suppose otherwise. Choose a linear dependence among them and
isolate the latest prefix that occurs with nonzero coefficient. Thus, for some $j\ge 1$, we can
write
\[
  uP_{a_1\cdots a_j}=\sum_{i<j}c_i\,uP_{a_1\cdots a_i}.
\]
Multiplying on the right by $P_{a_{j+1}\cdots a_k}x_\tau$ gives
\[
  uP_wx_\tau=\sum_{i<j}c_i\,uP_{a_1\cdots a_ia_{j+1}\cdots a_k}x_\tau.
\]
The left side is nonzero by the choice of $(f,w,\tau)$. Hence at least one scalar on the right is
nonzero. For such an $i$, put
\[
  w'=a_1\cdots a_ia_{j+1}\cdots a_k.
\]
The word $w'$ is obtained from $w$ by deleting the nonempty block $a_{i+1}\cdots a_j$, so
$|w'|<|w|$. It also has at most as many controls as $w$, hence $\ctrl(w')\le r$. Therefore
\[
  (\ctrl(w'),|w'|)\lexlt(r,|w|),
\]
and the nonzero scalar $uP_{w'}x_\tau$ contradicts the minimality of $(f,w,\tau)$. Thus the rows
in \eqref{eq:3.8} are linearly independent.

Every transition matrix preserves total row sum, and $u$ has row sum zero. Therefore every row in
\eqref{eq:3.8} lies in the zero-sum space $Z\subseteq\Q^Q$, which has dimension $n-1$. Since there
are $|w|+1$ independent prefix rows,
\begin{equation}\label{eq:3.9}
  |w|+1\le n-1,\qquad |w|\le n-2,\qquad |fw|\le n-1.
\end{equation}

We now determine the sign of the witness. By \eqref{eq:3.7}, since $w$ has exactly $r$ controls,
\[
  \nu_\tau(w)=|S|.
\]
Hence \eqref{eq:3.4} gives
\[
  uP_wx_\tau=\nu_\tau(fw)-\nu_\tau(w)=\nu_\tau(fw)-|S|.
\]
The nonextension assumption \eqref{eq:3.1} applies to the word $fw$ because \eqref{eq:3.9} gives
$|fw|\le n-1\le n$. Therefore
\[
  \nu_\tau(fw)\le|S|,
\]
and so $uP_wx_\tau\le 0$. But $uP_wx_\tau\neq 0$ by the choice of the witness. Consequently
\begin{equation}\label{eq:3.10}
  uP_wx_\tau=\nu_\tau(fw)-|S|<0.
\end{equation}

\section{A quotient dimension bound}

Recall that $V\subseteq Z$ consists of the zero-sum rows supported on $C$. Thus
\[
  \dim Z=n-1,\qquad\dim V=m-1,\qquad\dim(Z/V)=n-m.
\]
Free letters preserve $V$, and hence induce linear maps on $Z/V$. Controls need not preserve $V$,
so they need not act on $Z/V$.

Let $\overline{z}$ denote the class of $z\in Z$ in $Z/V$. Define
\begin{equation}\label{eq:4.1}
  W_{-1}=0,\qquad W_j=\Span\{\overline{uP_v} : \ctrl(v)\le j\}\subseteq Z/V\quad(j\ge 0),
\end{equation}
and put
\begin{equation}\label{eq:4.2}
  \delta_j=\dim W_j-\dim W_{j-1}.
\end{equation}
There is no restriction on $|v|$ in this definition. The initial letter $f$ has already been used
to create $u$. Thus $W_j$ and $\delta_j$, like the spaces $L_j$ below, depend on the chosen witness
through $u=u_f$. % [C5]

The spaces $W_j$ are nested and invariant under the free letters, and their dimension increments
telescope:
\begin{equation}\label{eq:4.3}
  \sum_{j=0}^{r}\delta_j=\dim W_r\le n-m.
\end{equation}

\subsection{The return argument in the quotient}

Fix $j$ and set $Y=W_j/W_{j-1}$, so $\dim Y=\delta_j$. Every free word of length $s$ acts as zero
on $Z/V$: it sends every zero-sum row into $V$. In particular, every such product is zero on $Y$.

For $h\ge 0$, let
\[
  Y_h=\sum_{a\in\Gamma^h}YP_a,
\]
where $P_a$ now denotes the induced action on $Y$. Then
\[
  Y=Y_0\supseteq Y_1\supseteq Y_2\supseteq\cdots,\qquad Y_s=0,\qquad
  Y_{h+1}=\sum_{a\in\Gamma}Y_hP_a.
\]
The chain is decreasing because $Y_1\subseteq Y$ and the recurrence preserves inclusions. If two
consecutive spaces are equal, the recurrence makes all later spaces equal. Thus every step before
zero strictly lowers dimension. Since $\dim Y=\delta_j$, it follows that $Y_{\delta_j}=0$. Since
$Y_{\delta_j}$ is the sum of the images $YP_a$ over all $a\in\Gamma^{\delta_j}$, each of those
images is zero. Hence every free word of length $\delta_j$ sends $W_j$ into $W_{j-1}$; the same is
true for every longer free word because $W_{j-1}$ is invariant under free letters. This also
covers $\delta_j=0$, when $W_j=W_{j-1}$.

\subsection{Lift the return to actual rows}

Define the row spaces
\begin{equation}\label{eq:4.4}
  L_{-1}=0,\qquad L_j=\Span\{uP_v : \ctrl(v)\le j\}\subseteq Z\quad(j\ge 0).
\end{equation}
Then $W_j=(L_j+V)/V$, and the full inverse image of $W_j$ is $L_j+V$. Appending a word $z$ gives
\begin{equation}\label{eq:4.5}
  L_jP_z\subseteq L_{j+\ctrl(z)}\qquad(j\ge 0).
\end{equation}
In particular, free letters preserve each $L_j$.

\begin{lemma}[Return to the cluster]\label{lem:4.1}
If $y\in L_j$ and $a$ is a free word with $|a|\ge\delta_j$, then
\begin{equation}\label{eq:4.6}
  yP_a\in L_{j-1}+(V\cap L_j).
\end{equation}
\end{lemma}

\begin{proof}
The quotient calculation says that $yP_a\in L_{j-1}+V$. It also belongs to $L_j$, since $a$ is
free. Hence it belongs to
\[
  (L_{j-1}+V)\cap L_j=L_{j-1}+(V\cap L_j).
\]
For this equality, write a row in the left-hand side as $e+v$, with $e\in L_{j-1}$ and $v\in V$.
Since both the row and $e$ lie in $L_j$, so does $v$.
\end{proof}

For $0\le j\le r$ and every tail $\sigma$,
\begin{equation}\label{eq:4.7}
  e\in L_{j-1},\quad\ctrl(z)\le r-j\quad\Longrightarrow\quad eP_zx_\sigma=0.
\end{equation}
When $j=0$, the row $e$ is zero. Otherwise, write $e$ as a linear combination of rows $uP_v$ with
$\ctrl(v)\le j-1$. Then $vz$ has at most $r-1$ controls, and \eqref{eq:3.6} annihilates every
summand.

\section{Mark the free slots}

Write the chosen suffix as
\[
  w=w_0b_1w_1\cdots b_rw_r,
\]
where the $b_i$ are controls and the $w_j$ are free words, possibly empty. Call $w_j$ \emph{long}
when $|w_j|\ge\delta_j$, and \emph{short} otherwise. A block with $\delta_j=0$ is long even if it
is empty.

In each long block, keep its first $\delta_j$ letters fixed and mark the remaining suffix as a
\emph{free slot}. Keep every short block and every control fixed.

\subsection{If no block is long}

In this case $|w_j|\le\delta_j-1$ for every $j$, so
\begin{equation}\label{eq:5.1}
  |fw|=1+r+\sum_{j=0}^{r}|w_j|\le\sum_{j=0}^{r}\delta_j\le n-m.
\end{equation}
The row $y=uP_wP_\tau$ is supported on $C$ and has zero sum. For each state of $C$, exactly $|S|$
of its $m$ right translates lie in $S$. Thus
\begin{equation}\label{eq:5.2}
  \sum_{g\in G}yT_g\one_S^\T=|S|\sum_{c\in C}y_c=0.
\end{equation}

Choose a free representative $\rho_g$ of each $g$ with $|\rho_g|\le m-1$, taking $\rho_1$ to be
empty. Such representatives exist because a shortest path in the Cayley graph has no repeated
vertices. Write
\[
  \tau\rho_g=\sigma_g\tau_g,
\]
where $\tau_g$ consists of the last $s$ letters. It is again a tail, and $|\sigma_g|=|\rho_g|$.
This convention includes $s=0$, when the tail is empty. Since $y$ is supported on $C$, the summand
of \eqref{eq:5.2} is
\begin{align*}
  yT_g\one_S^\T&=uP_{w\sigma_g}x_{\tau_g}\\
  &=\nu_{\tau_g}(fw\sigma_g)-\nu_{\tau_g}(w\sigma_g)\\
  &=\nu_{\tau_g}(fw\sigma_g)-|S|\le 0.
\end{align*}
Here \eqref{eq:3.7} applies because $w\sigma_g$ has $r$ controls, and \eqref{eq:3.1} applies
because $|fw\sigma_g|\le n-m+(m-1)=n-1$. For $g=1$, since $\rho_1$ is empty, we have
$\sigma_1=\varepsilon$ and $\tau_1=\tau$, so % [C6]
this is the strictly negative witness \eqref{eq:3.10}. That contradicts \eqref{eq:5.2}.

\subsection{Otherwise, group the fixed letters into bundles}

Let
\[
  k_0<k_1<\cdots<k_q
\]
be the indices of \emph{all} long blocks. For each one, write $w_{k_i}=\eta_i\rho_i$ with
$|\eta_i|=\delta_{k_i}$; the suffix $\rho_i$ is the marked slot. Grouping the intervening fixed
letters gives
\begin{equation}\label{eq:5.3}
  w=h\rho_0B_1\rho_1\cdots B_q\rho_q\upsilon.
\end{equation}
Here $h$ ends with $\eta_0$, the bundle $B_i$ ends with $\eta_i$, and $\upsilon$ is the fixed
suffix after the last slot. Thus
\begin{equation}\label{eq:5.4}
  \ctrl(h)=k_0,\qquad\ctrl(B_i)=k_i-k_{i-1},\qquad\ctrl(\upsilon)=r-k_q.
\end{equation}
Every bundle contains at least one control, although it may end in zero free letters when
$\delta_{k_i}=0$. There are no bundle maps when $q=0$.

Writing $h=C_0\eta_0$, we have $\ctrl(C_0)=k_0$. Since $u\in L_0$, \eqref{eq:4.5} gives
$uP_{C_0}\in L_{k_0}$. As $|\eta_0|=\delta_{k_0}$, Lemma~\ref{lem:4.1} then gives
\begin{equation}\label{eq:5.5}
  uP_h\in L_{k_0-1}+(V\cap L_{k_0}).
\end{equation}

For $1\le i\le q$, write
\[
  B_i=C_i\eta_i,
\]
where $C_i$ is the part of the bundle preceding the fixed return word $\eta_i$. Since $\eta_i$ is
free,
\[
  \ctrl(C_i)=\ctrl(B_i)=k_i-k_{i-1}.
\]
Starting at level $k_{i-1}$, the word $C_i$ contains exactly $k_i-k_{i-1}$ controls. Hence
\eqref{eq:4.5} gives
\[
  L_{k_{i-1}}P_{C_i}\subseteq L_{k_i}.
\]
The word $\eta_i$ is free and has length $\delta_{k_i}$, so Lemma~\ref{lem:4.1}, applied at level
$k_i$, gives
\[
  L_{k_i}P_{\eta_i}\subseteq L_{k_i-1}+(V\cap L_{k_i}).
\]
Combining the two inclusions yields
\begin{equation}\label{eq:5.6}
  L_{k_{i-1}}P_{B_i}=L_{k_{i-1}}P_{C_i}P_{\eta_i}\subseteq L_{k_i-1}+(V\cap L_{k_i})
  \qquad(1\le i\le q).
\end{equation}

\subsection{One count for all fixed letters}

Let $F$ be the number of fixed letters in $fw$, including the initial $f$ but excluding the final
tail. The marking gives the exact count
\begin{equation}\label{eq:5.7}
\begin{split}
  F&=1+|h|+\sum_{i=1}^{q}|B_i|+|\upsilon|\\
  &=1+r+\sum_{j=0}^{r}\min\{|w_j|,\delta_j\}.
\end{split}
\end{equation}
Among the $r+1$ free blocks, exactly $q+1$ are long and $r-q$ are short. Each short block saves at
least one letter against $\delta_j$, since its length is an integer strictly smaller than
$\delta_j$. Consequently,
\begin{equation}\label{eq:5.8}
\begin{split}
  F&\le 1+r+\sum_{j=0}^{r}\delta_j-(r-q)\\
  &=1+q+\sum_{j=0}^{r}\delta_j\le 1+q+n-m.
\end{split}
\end{equation}
Set
\begin{equation}\label{eq:5.9}
  N=n-F.
\end{equation}
Since $F\le|fw|\le n-1$, we have $N\ge 1$. Equations \eqref{eq:5.8} and \eqref{eq:3.9} give the
two inequalities needed below:
\begin{equation}\label{eq:5.10}
  N\ge m-1-q,\qquad\sum_{i=0}^{q}|\rho_i|=|fw|-F\le N-1.
\end{equation}
Any replacement slots of total length at most $N$ give a whole word, including $f$, of length at
most $n$.

\section{A relation among the free slots}

\subsection{Retain the new cluster component at each return}

At level $k_i$, a returned row is cluster-supported modulo $L_{k_i-1}$. Retain exactly the part
visible after discarding that lower level:
\begin{equation}\label{eq:6.1}
  E_i=\frac{V\cap L_{k_i}}{V\cap L_{k_i-1}}\cong\frac{L_{k_i-1}+(V\cap L_{k_i})}{L_{k_i-1}}
  \qquad(0\le i\le q).
\end{equation}
The map from $V\cap L_{k_i}$ to the quotient on the right sends a row to its class modulo
$L_{k_i-1}$. It is onto and has kernel $V\cap L_{k_i-1}$, so it induces the displayed isomorphism.
The denominator uses the level immediately below $k_i$, even if $k_i-k_{i-1}>1$.

Each intersection $V\cap L_j$ is invariant under every free letter. Every group element has a free
representative, so the intersection is invariant under every $T_g$. Therefore $T_g$ induces an
operator $T_g^{(i)}$ on $E_i$.

For $1\le i\le q$, the actual word $B_i$ defines a linear map
\[
  D_i:E_{i-1}\longrightarrow E_i.
\]
Represent a class in $E_{i-1}$ by $y\in V\cap L_{k_{i-1}}$. By \eqref{eq:5.6}, write
\[
  yP_{B_i}=e+v,\qquad e\in L_{k_i-1},\quad v\in V\cap L_{k_i},
\]
and set $[y]D_i=[v]$. A different decomposition changes $v$ by a row in $V\cap L_{k_i-1}$, so its
class is unchanged. If $y$ is changed by a row in $V\cap L_{k_{i-1}-1}$, multiplication by $B_i$
sends that change into $L_{k_i-1}$, by \eqref{eq:5.4} and \eqref{eq:4.5}; when $k_{i-1}=0$, the
change is zero. Thus the target class is again unchanged. Addition and scalar multiplication pass
through the same quotients, proving linearity.

Likewise \eqref{eq:5.5} defines an initial class $\alpha\in E_0$: write $uP_h=e+v$ and take $[v]$.
Define the final functional by
\[
  \lambda:E_q\longrightarrow\Q,\qquad [y]\longmapsto yP_\upsilon x_\tau.
\]
It is well-defined because a change in $V\cap L_{k_q-1}$ is annihilated by \eqref{eq:4.7}, using
$\ctrl(\upsilon)=r-k_q$.

\subsection{Why a slot depends only on its group element}

For free words $a_0,\dots,a_q$, put $g_i=\phi(a_i)\in G$.

\begin{lemma}\label{lem:6.1}
For arbitrary free words $a_0,\dots,a_q$,
\begin{equation}\label{eq:6.2}
  uP_{ha_0B_1a_1\cdots B_qa_q\upsilon}x_\tau
  =\alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_qT^{(q)}_{g_q}\lambda.
\end{equation}
\end{lemma}

\begin{proof}
By the definition of $\alpha$, we may write
\[
  uP_h=e_0'+v_0',\qquad e_0'\in L_{k_0-1},\qquad v_0'\in V\cap L_{k_0},
\]
with $[v_0']=\alpha\in E_0$. Since $a_0$ is free, the space $L_{k_0-1}$ is invariant under
$P_{a_0}$, and hence
\[
  e_0'P_{a_0}\in L_{k_0-1}.
\]
Moreover, $v_0'$ is supported on $C$. The action of a free word on a row supported on $C$ depends
only on its image under $\phi$, and therefore
\[
  v_0'P_{a_0}=v_0'T_{g_0}.
\]
Thus
\[
  uP_{ha_0}=e_0+v_0,
\]
where
\[
  e_0\in L_{k_0-1},\qquad v_0\in V\cap L_{k_0},\qquad [v_0]=\alpha T^{(0)}_{g_0}.
\]

We now proceed inductively. Suppose that, for some $0\le i<q$, after the $i$th free slot we have
\begin{equation}\label{eq:6.3}
  uP_{ha_0B_1a_1\cdots B_ia_i}=e_i+v_i,
\end{equation}
where
\[
  e_i\in L_{k_i-1},\qquad v_i\in V\cap L_{k_i},
\]
and
\[
  [v_i]=\alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_iT^{(i)}_{g_i}\in E_i.
\]
The bundle $B_{i+1}$ contains exactly $k_{i+1}-k_i$ controls. Therefore \eqref{eq:4.5} gives
\[
  e_iP_{B_{i+1}}\in L_{(k_i-1)+(k_{i+1}-k_i)}=L_{k_{i+1}-1}.
\]
By the definition of $D_{i+1}:E_i\longrightarrow E_{i+1}$, there are rows
\[
  e_{i+1}'\in L_{k_{i+1}-1},\qquad v_{i+1}'\in V\cap L_{k_{i+1}}
\]
such that
\[
  v_iP_{B_{i+1}}=e_{i+1}'+v_{i+1}'
\]
and
\[
  [v_{i+1}']=[v_i]D_{i+1}.
\]
Consequently
\[
  uP_{ha_0B_1a_1\cdots B_{i+1}}=\bigl(e_iP_{B_{i+1}}+e_{i+1}'\bigr)+v_{i+1}',
\]
where the expression in parentheses belongs to $L_{k_{i+1}-1}$.

Now multiply by the free word $a_{i+1}$. Free words preserve $L_{k_{i+1}-1}$, while $v_{i+1}'$ is
supported on $C$, and hence
\[
  v_{i+1}'P_{a_{i+1}}=v_{i+1}'T_{g_{i+1}}.
\]
It follows that
\[
  uP_{ha_0B_1a_1\cdots B_{i+1}a_{i+1}}=e_{i+1}+v_{i+1},
\]
with
\[
  e_{i+1}\in L_{k_{i+1}-1},\qquad v_{i+1}\in V\cap L_{k_{i+1}},
\]
and
\[
  [v_{i+1}]=[v_i]D_{i+1}T^{(i+1)}_{g_{i+1}}.
\]
This proves the induction.

Taking $i=q$, we obtain
\[
  uP_{ha_0B_1a_1\cdots B_qa_q}=e_q+v_q,
\]
where $e_q\in L_{k_q-1}$ and
\[
  [v_q]=\alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_qT^{(q)}_{g_q}.
\]
The suffix $\upsilon$ contains $r-k_q$ controls. Hence \eqref{eq:4.7} gives
\[
  e_qP_\upsilon x_\tau=0.
\]
Using the definition of $\lambda$, we conclude that
\begin{align*}
  uP_{ha_0B_1a_1\cdots B_qa_q\upsilon}x_\tau&=v_qP_\upsilon x_\tau\\
  &=[v_q]\lambda\\
  &=\alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_qT^{(q)}_{g_q}\lambda.
\end{align*}
This proves \eqref{eq:6.2}.
\end{proof}

Thus the scalar in \eqref{eq:6.2} depends on each free slot $a_i$ only through the group element
$\phi(a_i)$. In particular, a free slot may be replaced by any other free word representing the
same group element without changing the scalar pairing.

Applying Lemma~\ref{lem:6.1} to the original slots $a_i=\rho_i$ gives
\[
  uP_wx_\tau=\alpha T^{(0)}_{\phi(\rho_0)}D_1T^{(1)}_{\phi(\rho_1)}\cdots
  D_qT^{(q)}_{\phi(\rho_q)}\lambda.
\]
The left-hand side is nonzero. Hence every $E_i$ occurring in this composite is nonzero; if
$E_i=0$ for some $i$, the composite would factor through the zero vector space and therefore
vanish.

\subsection{The ordinary adjugate degree argument}

We use the following elementary fact. A resolvent here means only the formal inverse
$(I-tA_i)^{-1}=\sum_{h\ge 0}t^hA_i^h$.

\begin{lemma}[A product of resolvents]\label{lem:6.2}
Let $A_i$ act on a vector space $E_i$ of dimension $d_i\ge 0$, for $0\le i\le q$, and put
$p_i(t)=\det(I-tA_i)$. Suppose a polynomial $p(t)$ has a factorization
\[
  p(t)=H(t)\prod_{i=0}^{q}p_i(t),\qquad\deg H\le D-\sum_{i=0}^{q}d_i.
\]
For arbitrary linear maps $D_i:E_{i-1}\to E_i$, an element $\alpha\in E_0$, and a functional
$\lambda$ on $E_q$,
\begin{equation}\label{eq:6.4}
  [t^N]p(t)\,\alpha(I-tA_0)^{-1}D_1(I-tA_1)^{-1}\cdots D_q(I-tA_q)^{-1}\lambda=0
  \qquad(N\ge D-q).
\end{equation}
\end{lemma}

\begin{proof}
If some $E_i$ is zero, the composite is zero. Otherwise all $d_i>0$. The ordinary adjugate
identity gives
\[
  p_i(t)(I-tA_i)^{-1}=\adj(I-tA_i).
\]
Each entry of the adjugate is a determinant of size $d_i-1$, whose entries have degree at most
one. Its degree is therefore at most $d_i-1$; for $d_i=1$ the adjugate is the constant matrix
$(1)$. Distribute the scalar factors $p_i(t)$ to their respective resolvents. The expression whose
coefficient appears in \eqref{eq:6.4} becomes the polynomial
\[
  H(t)\,\alpha\adj(I-tA_0)D_1\adj(I-tA_1)\cdots D_q\adj(I-tA_q)\lambda.
\]
Its degree is at most
\[
  \deg H+\sum_{i=0}^{q}(d_i-1)\le\Bigl(D-\sum_{i=0}^{q}d_i\Bigr)+\sum_{i=0}^{q}(d_i-1)=D-q-1.
\]
Thus every coefficient of degree $N\ge D-q$ vanishes.
\end{proof}

Consider the flag in the $(m-1)$-dimensional space $V$:
\begin{equation}\label{eq:6.5}
  0=V\cap L_{-1}\subseteq V\cap L_0\subseteq\cdots\subseteq V\cap L_r\subseteq V.
\end{equation}
It is invariant under $A=\sum_{a\in\Gamma}T_{\phi(a)}$. The spaces $E_i$ in \eqref{eq:6.1} are
\emph{distinct adjacent quotients of this full flag}. Although some levels are skipped when
selecting $k_0,\dots,k_q$, the denominator of $E_i$ is still $V\cap L_{k_i-1}$, not
$V\cap L_{k_{i-1}}$ when $i\ge 1$.

Let $A_i$ be the operator induced on $E_i$, set $d_i=\dim E_i$, and write $p_i(t)=\det(I-tA_i)$.
In a basis adapted to the full flag, $I-tA|_V$ is block triangular, with the induced operators on
its successive quotients as diagonal blocks. Its determinant is the product of their
determinants. Hence
\begin{equation}\label{eq:6.6}
  p(t)=\det(I-tA|_V)=H(t)\prod_{i=0}^{q}p_i(t),\qquad\deg H\le(m-1)-\sum_{i=0}^{q}d_i.
\end{equation}
Here $H$ contains the factors from all omitted quotients, including $V/(V\cap L_r)$. Their
dimensions total $(m-1)-\sum_id_i$, and each determinant has degree at most its dimension.

Put $\cR_i(t)=(I-tA_i)^{-1}$. The degree count in our case is explicitly
\[
  \deg H+\sum_{i=0}^{q}(d_i-1)\le(m-1)-q-1.
\]
Recall from \eqref{eq:5.9} that $N=n-F$, where $F$ is the number of fixed letters in $fw$,
including the initial letter $f$. By \eqref{eq:5.10}, $N\ge m-1-q$. Hence Lemma~\ref{lem:6.2}
gives
\begin{equation}\label{eq:6.7}
  [t^N]p(t)\,\alpha\cR_0(t)D_1\cR_1(t)\cdots D_q\cR_q(t)\lambda=0.
\end{equation}

\subsection{Expand the resolvents as free slots}

For $0\le i\le q$, the operator $A_i$ induced on $E_i$ is
\[
  A_i=\sum_{a\in\Gamma}T^{(i)}_{\phi(a)}.
\]
Hence, for every $h\ge 0$,
\[
  A_i^h=\sum_{a_1,\dots,a_h\in\Gamma}T^{(i)}_{\phi(a_1\cdots a_h)}
  =\sum_{a\in\Gamma^h}T^{(i)}_{\phi(a)},
\]
where for $h=0$ the sum consists of the identity operator. Therefore
\begin{equation}\label{eq:6.8}
\begin{split}
  \cR_i(t)&=\sum_{h\ge 0}t^hA_i^h\\
  &=\sum_{h\ge 0}t^h\sum_{a\in\Gamma^h}T^{(i)}_{\phi(a)}\\
  &=\sum_{g\in G}\Biggl(\sum_{h\ge 0}\#\{a\in\Gamma^h : \phi(a)=g\}\,t^h\Biggr)T^{(i)}_g\\
  &=\sum_{g\in G}R_g(t)T^{(i)}_g.
\end{split}
\end{equation}
All equalities are identities in the ring of formal power series with coefficients in
$\End(E_i)$.

Substituting \eqref{eq:6.8} into the product of resolvents gives the following identity of scalar
formal power series:
\begin{multline*}
  \alpha\cR_0(t)D_1\cR_1(t)\cdots D_q\cR_q(t)\lambda\\
  =\sum_{(g_0,\dots,g_q)\in G^{q+1}}\Biggl(\prod_{i=0}^{q}R_{g_i}(t)\Biggr)
  \alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_qT^{(q)}_{g_q}\lambda.
\end{multline*}
Indeed, $G$ is finite, so each resolvent is a finite sum over $g\in G$ of scalar series times
operators, and the displayed formula is obtained by distributing these finite sums through the
fixed maps $D_i$.

Multiplying by $p(t)$ and taking the coefficient of $t^N$, equation \eqref{eq:6.7} becomes
\[
  0=\sum_{(g_0,\dots,g_q)\in G^{q+1}}\bigl[t^N\bigr]\Biggl(p(t)\prod_{i=0}^{q}R_{g_i}(t)\Biggr)
  \alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_qT^{(q)}_{g_q}\lambda.
\]
By the definition \eqref{eq:2.2},
\[
  \bigl[t^N\bigr]\Biggl(p(t)\prod_{i=0}^{q}R_{g_i}(t)\Biggr)=K_{q,N}(g_0,\dots,g_q).
\]
Consequently,
\begin{equation}\label{eq:6.9}
  \sum_{(g_0,\dots,g_q)\in G^{q+1}}K_{q,N}(g_0,\dots,g_q)\,
  \alpha T^{(0)}_{g_0}D_1T^{(1)}_{g_1}\cdots D_qT^{(q)}_{g_q}\lambda=0.
\end{equation}
Since $G^{q+1}$ is finite, coefficient extraction commutes with the sum. Thus no convergence issue
arises; only the coefficients of the formal series through degree $N$ are involved.

\subsection{Every term has one sign, and the witness is strict}

For each $g\in G$, choose a shortest free representative $\widehat g$. For a tuple
$\bg=(g_0,\dots,g_q)$, put
\[
  z_{\bg}=h\widehat{g_0}B_1\widehat{g_1}\cdots B_q\widehat{g_q}\upsilon.
\]
By Lemma~\ref{lem:6.1}, specifically \eqref{eq:6.2}, the relation \eqref{eq:6.9} is a relation
among pairings of actual words:
\begin{equation}\label{eq:6.10}
  \sum_{\bg\in G^{q+1}}K_{q,N}(\bg)\,uP_{z_{\bg}}x_\tau=0.
\end{equation}
Every $z_{\bg}$ has exactly $r$ controls. If its weight is positive, Lemma~\ref{lem:2.1} gives
\[
  |fz_{\bg}|=F+\sum_{i=0}^{q}\ell(g_i)\le F+N=n.
\]
Neutrality \eqref{eq:3.7} and the failure-of-extension assumption \eqref{eq:3.1} then imply
\begin{equation}\label{eq:6.11}
  uP_{z_{\bg}}x_\tau=\nu_\tau(fz_{\bg})-\nu_\tau(z_{\bg})=\nu_\tau(fz_{\bg})-|S|\le 0.
\end{equation}
Terms with zero weight contribute zero regardless of their word lengths.

Now take the tuple represented by the original slots $\rho_0,\dots,\rho_q$. By \eqref{eq:5.10},
\[
  \sum_{i=0}^{q}\ell(g_i)\le\sum_{i=0}^{q}|\rho_i|\le N-1,
\]
so its weight is strictly positive. Replacing those slots by the chosen shortest representatives
preserves the scalar by \eqref{eq:6.2}. Consequently,
\[
  uP_{z_{\bg}}x_\tau=uP_wx_\tau<0.
\]
The left side of \eqref{eq:6.10} is therefore a nonnegative combination of nonpositive numbers
with a strictly negative contribution. It cannot equal zero. This contradiction proves
Theorem~\ref{thm:ext}.

The argument includes empty slots and $q=0$, when there is one quotient and one resolvent, with no
bundle maps.

\section{From relative extension to a reset word}

\subsection{A short first compression}

The following lemma is a regular-cluster version of the initial compression argument used for
one-cluster automata with prime cycle; compare~\cite[Claim~2]{SteinbergOneCluster}. The bound
below comes from the same ascending-chain dimension argument as
in~\cite[Lemma~2]{SteinbergOneCluster}; see also the singleton-start argument
in~\cite[Sec.~7]{ZhuOneCluster}.

\begin{lemma}\label{lem:7.1}
Suppose the automaton is synchronizing and $m\ge 2$, and fix any tail $\tau$. % [C1]
There is a word $w_0$ with $|w_0|\le n-m+1$ such that $w_0\tau:C\to C$ is not injective.
\end{lemma}

\begin{proof}
Recall that $c=\one_C$ is the characteristic row vector of $C$. Let $D=n-m+1$ and suppose every
$w\tau$, $|w|\le D$, is injective on $C$. Since $Q\tau=C$, the matrix $P_\tau$ has rank $m$, and
\[
  E=\Q c+\ker(\,\cdot P_\tau)\quad\text{has dimension }1+n-m=D.
\]
The sum is direct because $cP_\tau=c\neq 0$.

If $|w|\le D$, then $w\tau:C\to C$ is injective and hence, since $C$ is finite, a permutation of
$C$. Therefore
\[
  cP_wP_\tau=c,
\]
and so
\[
  (cP_w-c)P_\tau=0.
\]
Thus $cP_w-c\in\ker(\,\cdot P_\tau)$, whence
\[
  cP_w\in\Q c+\ker(\,\cdot P_\tau)=E.
\]
Put $\cO_i=\Span\{cP_w : |w|\le i\}$. For $0\le i\le D$, every generator $cP_w$ of $\cO_i$ has
$|w|\le D$, and hence $\cO_i\subseteq E$. Starting with $\dim\cO_0=1$, these $D$ inclusions cannot
all strictly increase dimension. Thus $\cO_i=\cO_{i+1}$ for some $i<D$. This equality makes $\cO_i$
invariant under every letter, so $cP_w\in E$ for every word $w$.

Every row $x\in\ker(\,\cdot P_\tau)$ has total sum zero: since $P_\tau\one=\one$, we have
\[
  x\one=xP_\tau\one=0.
\]
On the other hand, $cP_w$ has total sum $m$. Its coefficient of $c$ in $E$ must therefore be $1$,
giving $cP_wP_\tau=c$ for every word. For a reset word the left side is $m$ times a single state
row, and cannot equal $c$ when $m\ge 2$. This is a contradiction.
\end{proof}

\subsection{Assemble the extensions}

If $m=1$, any tail is already a reset word, proving the stated bound. Assume $m\ge 2$. Fix a tail
$\tau$, choose $w_0$ from Lemma~\ref{lem:7.1}, and choose a fibre $S_1\subseteq C$ of $w_0\tau$
with $|S_1|\ge 2$.

Starting with $S_1$, repeatedly apply Theorem~\ref{thm:ext}. This is the usual relative-extension
iteration; compare~\cite[Conjecture~1]{KKS} and~\cite[Sec.~8]{ZhuOneCluster}. Each step replaces a
proper subset $S\subset C$ by
\[
  \{c\in C : c\cdot v\sigma\in S\},
\]
where $|v\sigma|\le n+s$ and the cardinality strictly increases. After at most $m-2$ steps this
reaches $C$. Prepending the successive extension words gives a word $z$ such that
\[
  Cz\subseteq S_1,\qquad |z|\le(m-2)(n+s).
\]
Hence $\tau zw_0\tau$ resets all of $Q$, and its length is at most
\[
  s+(m-2)(n+s)+(n-m+1)+s=(m-1)(n-1)+ms.
\]

\subsection{The universal tail bound}

Let $Q_i$ be the set of states reachable from $Q$ by free words of length $i$, taking the union
over all such words. Then
\[
  Q=Q_0\supseteq Q_1\supseteq Q_2\supseteq\cdots\supseteq C,\qquad Q_s=C.
\]
The sets contain $C$ because free words permute $C$. The chain is decreasing because a word of
length $i+1$ is a first letter followed by a word of length $i$. If $Q_i=Q_{i+1}$, the recurrence
$Q_{i+1}=\bigcup_{a\in\Gamma}Q_ia$ makes all later sets equal. Thus the chain drops strictly until
it reaches $C$, which takes at most $n-m$ steps. Every free word of length $n-m$ therefore sends
$Q$ into $C$.

We may consequently apply the reset estimate with $s=n-m$, obtaining Theorem~\ref{thm:reset}.
This bounds the \emph{least} admissible tail length; an initially specified, larger value of $s$
need not itself be at most $n-m$.

\section*{Formalization}

The argument of this paper has been formalized in Lean~4 with Mathlib. The formalization follows
the paper: each numbered statement is one declaration, and Theorems~\ref{thm:ext}
and~\ref{thm:reset} are proved from these declarations by the argument given here. The development
contains no \texttt{sorry}, and the two main theorems depend only on the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formalization is in the repository
\url{https://github.com/empath-nirvana/cerny-regular-clusters}. The names below are declarations
in the namespace \texttt{Cerny.RegularClusters}, in the file
\texttt{Cerny/RegularClusters/Paper.lean}.

\begin{center}
\footnotesize
\begin{tabular}[t]{@{}ll@{}}
Paper & Lean declaration\\\hline
Theorem~\ref{thm:ext} & \texttt{theorem\_1\_1}\\
Theorem~\ref{thm:reset} & \texttt{theorem\_1\_2}\\
\eqref{eq:2.1} & \texttt{two\_one}\\
Lemma~\ref{lem:2.1}, \eqref{eq:2.2}, \eqref{eq:2.3} & \texttt{lemma\_2\_1}\\
claim on $H_U$ (Section~2) & \texttt{HU\_claim}\\
\eqref{eq:2.4} & \texttt{two\_four}\\
\eqref{eq:2.5} & \texttt{two\_five}\\
\eqref{eq:3.1} & \texttt{NoExt}\\
\eqref{eq:3.2} & \texttt{three\_two}\\
\eqref{eq:3.3} & \texttt{three\_three}\\
\eqref{eq:3.4} & \texttt{three\_four}\\
\eqref{eq:3.5} & \texttt{three\_five}\\
a nonzero triple exists & \texttt{exists\_nonzero}\\
a minimal witness exists & \texttt{exists\_minWitness}\\
$f$ is a control & \texttt{MinWitness.f\_ctrl}\\
\eqref{eq:3.6} & \texttt{MinWitness.three\_six}\\
\eqref{eq:3.7} & \texttt{MinWitness.three\_seven}\\
\eqref{eq:3.8} & \texttt{MinWitness.three\_eight}\\
\eqref{eq:3.9} & \texttt{MinWitness.three\_nine}\\
\eqref{eq:3.10} & \texttt{MinWitness.three\_ten}\\
\eqref{eq:4.1} & \texttt{Wq}\\
\eqref{eq:4.2} & \texttt{delta}\\
\eqref{eq:4.3} & \texttt{four\_three}\\
Section~4.1 & \texttt{return\_in\_quotient}\\
\eqref{eq:4.4} & \texttt{Lv}\\
\eqref{eq:4.5} & \texttt{four\_five}\\
Lemma~\ref{lem:4.1}, \eqref{eq:4.6} & \texttt{lemma\_4\_1}\\
\eqref{eq:4.7} & \texttt{four\_seven}\\
\eqref{eq:5.1} & \texttt{five\_one}\\
\end{tabular}\hfill
\begin{tabular}[t]{@{}ll@{}}
Paper & Lean declaration\\\hline
\eqref{eq:5.2} & \texttt{five\_two}\\
Section~5.1 & \texttt{short\_case}\\
\eqref{eq:5.3}, \eqref{eq:5.4} & \texttt{Slots}, \texttt{exists\_slots}\\
\eqref{eq:5.5} & \texttt{five\_five}\\
\eqref{eq:5.6} & \texttt{five\_six}\\
\eqref{eq:5.7} & \texttt{five\_seven}\\
\eqref{eq:5.8} & \texttt{five\_eight}\\
\eqref{eq:5.9} & \texttt{Slots.N}\\
\eqref{eq:5.10} & \texttt{five\_ten}\\
\eqref{eq:6.1} & \texttt{Equo}, \texttt{six\_one}\\
$D_i$ (Section~6.1) & \texttt{exists\_D}\\
$\alpha$ (Section~6.1) & \texttt{exists\_alpha}\\
$\lambda$ (Section~6.1) & \texttt{exists\_lambda}\\
Lemma~\ref{lem:6.1}, \eqref{eq:6.2} & \texttt{lemma\_6\_1}\\
\eqref{eq:6.3} & \texttt{six\_three}\\
Lemma~\ref{lem:6.2}, \eqref{eq:6.4} & \texttt{lemma\_6\_2}\\
\eqref{eq:6.5} & \texttt{six\_five}\\
\eqref{eq:6.6} & \texttt{six\_six}\\
\eqref{eq:6.7} & \texttt{six\_seven}\\
\eqref{eq:6.8} & \texttt{six\_eight}\\
\eqref{eq:6.9} & \texttt{six\_nine}\\
\eqref{eq:6.10} & \texttt{six\_ten}\\
\eqref{eq:6.11} & \texttt{six\_eleven}\\
Section~6.5 & \texttt{long\_case}\\
Lemma~\ref{lem:7.1} & \texttt{lemma\_7\_1}\\
Section~7.2 & \texttt{iterate\_extension}\\
Section~7.2 & \texttt{reset\_estimate}\\
Section~7.3 & \texttt{universal\_tail}\\
\end{tabular}
\end{center}

\section*{Acknowledgements}

The author thanks Benjamin Steinberg, who posed the question of regular clusters and helped
clarify and rewrite the proof presented here. The proofs in this paper are AI-written: the work was
developed with AI assistance (Claude, via Claude Code, and ChatGPT) and formalized in Lean~4; the
author directed the work.

\end{document}